\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Two-ended Sobolev censorship}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Sharp Sobolev Threshold for Strong Cosmic Censorship in the Two-Ended Spherically Symmetric Einstein--Maxwell--Scalar Field System},
  pdfsubject={Sharp Sobolev regularity of future spacetime extensions},
  pdfkeywords={strong cosmic censorship, weak null singularity, Sobolev extension}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\W}{C^0\cap W^{1,p}_{\loc}}
\newcommand{\Wone}{C^0\cap W^{1,1}_{\loc}}
\newcommand{\Du}{\mathscr D_u}
\newcommand{\Dv}{\mathscr D_v}

\allowdisplaybreaks[2]
\begin{document}
\title{A Sharp Sobolev Threshold for Strong Cosmic Censorship in the Two-Ended Spherically Symmetric Einstein--Maxwell--Scalar Field System}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We establish a sharp Sobolev extension theorem for smooth admissible two-ended asymptotically flat spherically symmetric Einstein--Maxwell--real massless scalar developments satisfying the two event-horizon radiation lower bounds of Luk--Oh. A future nondegenerate $C^0\cap W^{1,1}_{\loc}$ metric extension exists, but no future $C^0\cap W^{1,p}_{\loc}$ metric extension exists for any $p>1$. In the nonexistence assertion, the extension need not preserve spherical symmetry, and no identification with the reference compactification is prescribed. The principal local tool is a bounded angular-projection current that transfers the blow-up of the area-radius derivative to arbitrary extension charts. For zero-radius endpoints we combine null focusing with an observer coarea estimate and weighted transverse variation. A separate exterior-entry argument and the known interior estimates then yield the global result. We also establish convex-integrability and quantitative Lorentz transfer estimates for positive-radius collars.
\end{abstract}


\section{Introduction and main results}
Strong cosmic censorship concerns the extendibility of maximal globally hyperbolic developments of generic initial data. In the two-ended spherical model we determine the Sobolev threshold for metric extension without restricting the geometry of the extension.

An extension is a smooth isometric embedding into a smooth manifold of the same dimension with a continuous nondegenerate Lorentzian metric and proper open image. A future extension has a nonempty timelike-accessible future boundary in the sense of \cite[Section 2]{Sbierski}. No symmetry, matter-field extension, or field equation on the added side is required. Write
\[
\mathcal S^+(g)=\{p\in[1,\infty]:g\text{ has a future }\W\text{ metric extension}\}.
\]
\begin{theorem}\label{main}
Let $(\mathcal M,g,\phi,F)$ be the smooth maximal globally hyperbolic future development of an admissible two-ended asymptotically flat spherically symmetric Einstein--Maxwell--real massless scalar initial data set with fixed charge $e\ne0$ and $\omega_0>2$, in the sense of \cite[Definition 3.1]{LO1}. Assume on both event horizons the integrated radiation lower bounds (5.15) in \cite[Theorem 5.7]{LO1}, in the respective gauges and with the exponents specified there. Then
\[
\boxed{\mathcal S^+(g)=\{1\}.}
\]
More generally, no continuous future extension admits a relatively compact future graph chart with original-side connection coefficients in $L^p$ on the below-graph region, for any $p>1$.
\end{theorem}
\begin{corollary}\label{gen}
Fix $\omega_0>2$. For smooth admissible data whose future developments satisfy
\[
\mathfrak L_{(\omega_0)\infty}\ne0,\qquad
\mathfrak L'_{(\omega_0)\infty}\ne0
\]
in the notation of \cite[Definitions 3.9 and 3.11]{LO1}, the same conclusion holds. These are the smooth members of the nonvanishing classes in \cite[Theorems 3.14 and 3.18]{LO1}; the openness and density statements are understood in the respective source topologies.
\end{corollary}
For clarity, the radiation assumption in Theorem \ref{main} has the following form on each end. In the horizon gauge of \cite[Theorem 5.1]{LO1}, let $s>2$ be a Price-law decay exponent, so that $|\phi|+|\partial_v\phi|\le Ev^{-s}$. There is a noninteger $\alpha$ with
\begin{equation}\label{eq:horizon-lower}
 \lceil\alpha\rceil\in[3,4s-2),\qquad
 \int_1^\infty v^\alpha |\partial_v\phi|^2\,\dd v=\infty.
\end{equation}
The other end has its own permissible exponents and the exchanged advanced coordinate. The hypothesis is an integrated lower bound; a pointwise lower asymptotic for the radiation is not required.

We use the open smooth spacetime to the future of the initial hypersurface; its initial data serve as reference values, and extensions only to the past of that hypersurface do not count. For the extension metric, $W^{1,p}_{\loc}$ refers to its components in smooth extension charts. This condition is invariant under smooth changes of extension charts on compact subsets; no regularity of a transition map up to a singular reference boundary is assumed. In a relatively compact chart with a continuous nondegenerate metric, metric compatibility and the Christoffel formula identify the first-order $L^p$ bounds on the smooth original side. For $p=2$, the result therefore gives the metric formulation of the square-integrable-connection obstruction. It does not require the scalar or Maxwell fields to extend, or an extension solving the field equations.

\subsection*{Position relative to earlier results}
The work of Dafermos \cite{Dafermos2005} established the coexistence of continuous metric extension and mass inflation in a characteristic initial value problem for this system. The Price-law estimates of Dafermos--Rodnianski \cite{DR2005} and the two papers of Luk--Oh \cite{LO1,LO2} establish the framework for the two-ended Cauchy problem. In particular, Luk--Oh prove unrestricted $C^2$ future-inextendibility for their generic data class. Their Appendix C also proves non-$L^p$ blow-up of connection coefficients for every $p>1$ in a particular continuous extension gauge. The latter statement alone does not rule out a different extension: the transition map between two smooth coordinate systems on the original spacetime need not be regular at the singular boundary.

This distinction is important for low-regularity strong cosmic censorship. Sbierski \cite[Theorem 4.31]{Sbierski} proves unrestricted locally Lipschitz future-inextendibility for small generic perturbations in this model; his Appendix A develops an exterior geodesic argument. His curvature-based work \cite{SbierskiCurvature} treats Lipschitz inextendibility for weak null singularities under curvature blow-up hypotheses without symmetry assumptions, and identifies the $C^0\cap W^{1,p}_{\loc}$ problem for $1<p<\infty$ as a further regularity question. Cameron--Sbierski \cite{CSUniqueness} exhibit difficulties with uniqueness of continuous extension structures at null boundaries. Their subsequent Sobolev obstruction \cite[Theorem 1.1]{CS} assumes strongly spherically symmetric extensions with the stated local boundary equivalence; their Corollary 4.2 treats small generic Reissner--Nordstr\"om perturbations. Their Section 3.3 illustrates the role of the boundary-equivalence assumption in local models.

For a broader perspective on the role of regularity in strong cosmic censorship, see the survey of Van de Moortel \cite{VdMSurvey}. In the same Einstein--Maxwell--scalar field model, Gautam \cite{GautamTails} obtains higher-order decay estimates and late-time tail results for compactly supported admissible data without a smallness assumption, with applications to generic mass inflation. Van de Moortel \cite{VdMGlobal} constructs asymptotically flat black holes, including two-ended solutions with an uncharged scalar field, in which a singular Cauchy horizon coexists with a spacelike singularity. The companion work \cite{VdMTransition} provides quantitative estimates near the transition between these two types of singularities. These developments motivate treating both positive-radius and collapsing endpoints in the Sobolev extension problem. They address the geometry and asymptotics of the original development, whereas the question here is whether its metric admits an extension of a specified Sobolev regularity in arbitrary smooth extension charts.

The main contribution of Theorem \ref{main} is the exclusion for all $p>1$ in arbitrary continuous future extension charts of the given spherical developments, under the integrated radiation bounds, without a perturbative smallness assumption. The $W^{1,1}$ existence direction uses the established interior estimates of Luk--Oh. The exclusion direction requires a new geometric transfer of the reference blow-up and a treatment of every possible future endpoint, including collapsing spheres. Neither the spherical action nor its infinitesimal generators are required to extend. No rigidity or equivalence theorem for the candidate extension is used.

\subsection*{Structure of the proof}
The proof separates the geometric transfer problem from the analytic properties of the Einstein development. At a positive-radius face, the rotation momenta of almost every chart observer are bounded by its total acceleration. This makes it possible to test a bounded angular current against functions of the reference null coordinate; its divergence detects the singular radial derivative even when the observer's null boost is unbounded. At zero radius the angular projection itself can degenerate, so a different argument uses the radius as a clock. The estimates on the original-side null expansions then constrain the measure of observers reaching such an endpoint. Finally, the quotient geometry and an exterior-entry lemma ensure that the possible endpoint types exhaust the future graph. The proof uses the following mechanisms.
\begin{center}
\begin{tabular}{@{}p{.24\textwidth}p{.31\textwidth}p{.34\textwidth}@{}}
\toprule
Endpoint & Analytic mechanism & Required original-side input\\
\midrule
Open face, $r>0$ & Bounded angular current; fibre averaging & Two nonpositive expansions and a transverse lower envelope\\
Positive-radius corner & Observer momentum and volume comparison & One integrable tangential envelope\\
Zero radius, $r\to0$ & Radius coarea, focusing, and transverse variation & Ray-entry bounds in a trapped sublevel region\\
\bottomrule
\end{tabular}
\end{center}
Propositions \ref{orlicz-transfer} and \ref{rearrangement-transfer} strengthen the local mechanism at the level of convex integrals and decreasing rearrangements. They do not change the radiation hypothesis or assert a logarithmic threshold for Einstein developments. In particular, the global theorem only uses the power-integrability obstruction; its proof is independent of the refined Lorentz estimates.

The proof will use the original Einstein equations in the following normalization:
\begin{equation}\label{eq:ein}
 g=-2a\,\dd u\,\dd v+r^2\sigma_{\Sph^2},\quad a=\Omega^2/2,
 \qquad
 \begin{cases}
 \partial_u(r_u/a)=-r\phi_u^2/a,\\
 \partial_v(r_v/a)=-r\phi_v^2/a,\\
 \partial_u(rr_v)=\partial_v(rr_u)=-\dfrac a2(1-e^2/r^2).
 \end{cases}
\end{equation}
The notation for the metric is $g_{uv}=-a$. The scalar convention agrees with (2.3)--(2.4) of \cite{LO1}. The prescribed radiation bounds enter the horizon matching and anchored coverage in Sections \ref{sec:coverage}--\ref{sec:source}; the exterior estimates are used in Section \ref{sec:source}. We do not assume a priori a nondegenerate terminal flux, a differentiable boundary identification, or a spacelike $r=0$ boundary.

\section{Observers and positive-radius faces}\label{sec:pos}
We use the future graph chart theorem and the timelike geodesic endpoint theorem, \cite[Propositions 2.6 and 2.11]{Sbierski}. In a relatively compact chart below a Lipschitz future graph $t=f(z)$, let $T=\lambda^{-1}\partial_t$, $\lambda=\sqrt{-g_{tt}}$, where $t$ is the candidate chart time and $z\in\R^3$. We work on the below-graph region, which is contained in the smooth original image, and the graph itself is outside that image by the cited chart theorem. The chart is chosen with relatively compact closure in a smooth extension coordinate neighborhood, with uniform cone bounds. Thus $T$ is uniformly timelike and the coordinate metric, inverse metric, volume density $\omega$ and $\lambda^{\pm1}$ are bounded, with $\omega$ bounded below. All $L^p$ assumptions below concern the relevant open original-side region with its metric volume measure, equivalent to chart Lebesgue measure. On the original image, $T$ is smooth. Its positive observer norm on vectors is defined by $|X|_T^2=g(X,X)+2g(X,T)^2$; on tensors use the induced positive norm. These norms are uniformly equivalent to the coordinate norms. Metric compatibility and the connection formula give
\begin{equation}\label{eq:reg}
 |\nabla T|_T\le C|\Gamma|,\qquad |\Gamma|\le C|\partial g|.
\end{equation}
For example, $\partial_t$ and $\lambda$ are bounded and $|\partial\lambda|\le C|\partial g|\le C'|\Gamma|$ on the smooth image. Thus along almost every vertical line, $\int |A|_T\dd\tau<\infty$ for $A=\nabla_TT$ and $\dd\tau=\lambda\dd t$, by Fubini, even at $p=1$. Restricting to a measurable family that eventually lies in a reference region is legitimate: its terminal pieces can be exhausted by countably many subfamilies with a common starting time or regular reference level and uniform bounds on any finite, line-dependent constants. Such restrictions never assert differentiability of the terminal-label map.

\begin{lemma}\label{angular-current}
On a smooth warped product $g=g_B+r^2\sigma_{\Sph^2}$, let $T$ be the unit timelike chart observer. Write $U=T_{\mathrm{ang}}$ for its orthogonal projection onto the spherical tangent space, $q=g(U,U)\ge0$, and
\[
 W=\frac{U}{1+q}.
\]
Then $W$ is uniformly bounded in the observer norm and annihilates every base function. In any smooth part of the candidate chart,
\begin{equation}\label{eq:div}
 \diver W=-\frac{2}{(1+q)^2}T(\log r)+\mathcal E,
 \qquad |\mathcal E|\le C|\nabla T|_T.
\end{equation}
The constant is absolute; in particular no bound on the boost of $T$ relative to the original null frame is assumed.
\end{lemma}
\begin{proof}
We give the calculation in a local orthonormal frame $E_1,E_2$ of the spherical tangent plane. As $g(U,T)=q$, $|U|_T^2=q+2q^2$ and $|W|_T\le\sqrt 2$. The base component $T_B=T-U$ satisfies $g(\nabla_{E_i}T_B,E_j)=T(\log r)\delta_{ij}$ by the warped-product connection formula; this identity is valid also when the coefficients of $T_B$ depend on angle. The horizontal contribution to $\diver U$ vanishes: for a horizontal vector field $X$, $\nabla_X U$ is vertical. Consequently
\[
 \diver U=\sum_{i=1}^2g(\nabla_{E_i}T,E_i)-2T(\log r),\qquad
 U(q)=2g(\nabla_U T,U)-2q T(\log r).
\]
Differentiating $W$ gives the claimed identity with
\[
 \mathcal E=\frac{\sum_i g(\nabla_{E_i}T,E_i)}{1+q}
             -\frac{2g(\nabla_U T,U)}{(1+q)^2}.
\]
For the estimate note that $\sum_i |E_i|_T^2=2+2q$ and $|U|_T^2=q+2q^2$. Lorentzian contraction of vectors is bounded by the product of their observer norms, and the tensor norm of $\nabla T$ controls its operator norm. Thus both fractions are bounded by fixed multiples of $|\nabla T|_T$. This is a pointwise identity on the original side only, and no angular projection is extended beyond it.
\end{proof}

\begin{lemma}\label{pos}
Let $I\times(V_0,1)\times\Sph^2$ be a spherical reference collar, with $I$ bounded, $0<c\le r\le C$, $0<a\le C$ and, on the late part,
\[
 r_u\le0,\qquad -r_V\ge m(V)\ge0.
\]
Here $m$ is locally integrable. Suppose a positive-measure family of verticals in a relatively compact candidate future graph eventually stays in the collar, with $u$ in a fixed compact subinterval of the interior of $I$ and $V\to1$. Let $D$ be the overlap of the below-graph chart with the reference collar (restricted to the late range where the displayed signs hold). If the original-side connection is in $L^p(D)$, $1\le p\le\infty$, then $m\in L^p(V_1,1)$ for a sufficiently late $V_1$. More quantitatively, with a constant depending on the selected tube and the collar but not on the test function,
\begin{equation}\label{eq:duality}
 \int_{V_1}^1 m(V)\psi(V)\,\dd V
 \le C_*\int_D\psi(V)(1+|\Gamma|)\,\dd\mu_g
 \le C_*' (1+\|\Gamma\|_{L^p(D)})\|\psi\|_{p'}
\end{equation}
for every nonnegative $\psi\in C_c^\infty(V_1,1)$. The conjugate exponent is $p'=\infty$ at $p=1$ and $p'=1$ at $p=\infty$. The overlap $D$ is fixed before the selection of a uniform crossing family and before the choice of the temporal test. In particular, $L^p$ control on the entire below-graph chart suffices. No lower bound for $a$, tangential derivative envelope, or null-velocity bound is needed for this lemma.
\end{lemma}
\begin{proof}
Let $X_i(n)=e_i\times n$ ($i=1,2,3$) be the rotation fields and $J_i=g(X_i,T)$. Their Killing equation yields, for $A=\nabla_T T$,
\[
 |T J_i|=|g(X_i,A)|\le (r^2+J_i^2)^{1/2}|A|_T.
\]
Indeed $A\perp T$ and the spatial projection of $X_i$ to $T^\perp$ has squared norm $g(X_i,X_i)+J_i^2\le r^2+J_i^2$. Because $D$ is of finite metric volume, $\Gamma\in L^p(D)$ implies $\Gamma\in L^1(D)$. Fubini on the measurable overlap yields finite total acceleration on the part of almost every vertical contained in $D$; in particular this holds on its eventual terminal interval in $D$. Starting the estimate at a regular point of that interval, Gr\"onwall applied to $(1+J_i^2)^{1/2}$ bounds $J_i$ up to the endpoint. The rotation fields on the unit sphere satisfy $\sum_i \sigma(X_i,Y)^2=\sigma(Y,Y)$ for tangent $Y$. Therefore $q=\sum_i J_i^2/r^2$ is bounded along each such line. Restrict to a positive-measure subset $E$ with uniform $q$ bound, common terminal $V$ interval and a uniform chart-time collar. By countable exhaustion, the spatial parameters can also be restricted to a compactly contained base box and the terminal time intervals to a common positive margin above the chart bottom. The graph is continuous and its values on the closed base box lie strictly inside the chart time range. Thus the closure in the extension chart of the selected terminal tube is compactly contained in that chart. Choose a smooth nonnegative candidate-chart cutoff $\zeta$, with compact support away from its bottom and sides, equal to one on that closure. Choose a nonnegative smooth $\eta(u)$ compactly supported in the interior of $I$, equal to one on the same tube.

For a fixed $\psi$ as above, the support of the reference factors $\eta(u)\psi(V)$ is contained in a compact set $K\Subset I\times(V_0,1)\times\Sph^2$, since the entire sphere is compact. Its image under the embedding is compact in the extension and does not meet the future graph. Intersecting with $\operatorname{supp}\zeta$ confines the support away from the chart boundary as well. Hence $\zeta\eta(u)\psi(V)W$ extends by zero as a smooth compactly supported vector field on the below-graph region, even if the overlap has multiple components. No boundary regularity or graph-cutoff limit is needed. Integrating its divergence, and using Lemma \ref{angular-current} and $W(u)=W(V)=0$, gives
\begin{equation}\label{eq:angular-test}
 \int \zeta\eta\psi(V)\frac{2[-T(\log r)]}{(1+q)^2}\,\dd\mu_g
 \le C\int_D \psi(V)(1+|\Gamma|)\,\dd\mu_g.
\end{equation}
Indeed, the product rule gives the error terms $\zeta\eta\psi\mathcal E$ and $\eta\psi W(\zeta)$, bounded in absolute integral by the right-hand side using \eqref{eq:reg} and the uniform observer-norm bound on $W$. The only differentiated cutoff is $\zeta$; its derivative is controlled by boundedness of $W$ in chart components. The integrand on the left is nonnegative everywhere on its support, since both $T(u)$ and $T(V)$ are positive on future timelike curves and the radius derivatives are nonpositive. On $E$, $r$ and $q$ are uniformly bounded and
\[
 -T(\log r)\ge r^{-1}m(V)T(V).
\]
In chart variables $T(V)=\lambda^{-1}\partial_t V$ and $\dd\mu_g=\omega\dd t\dd z$. Substitution on each selected vertical therefore yields the lower bound $c_*|E|\int_{V_1}^1 m(V)\psi(V)\dd V$. No bound on $\partial_t V$ is used: the derivative cancels exactly. The reference volume density $ar^2\dd u\dd V\dd\sigma$ is bounded above and $I$ and the sphere have finite measure, so H\"older's inequality gives the second estimate in \eqref{eq:duality}, also when $p'=1$. The usual duality on nonnegative tests (then on arbitrary tests using absolute values and approximation) forces $m\in L^p(V_1,1)$. This contradicts failure of $L^p$ on every terminal interval, whenever that failure is assumed.
\end{proof}

\begin{proposition}\label{orlicz-transfer}
Assume the collar and positive-measure crossing hypotheses of Lemma \ref{pos}, and assume only that the original-side connection belongs to $L^1(D)$ on the fixed overlap defined there. In particular $D$ contains the eventual terminal intervals before any uniform-family selection and is independent of the nonnegative temporal test. In reference coordinates put
\[
 D_V=\{(u,\vartheta):(u,V,\vartheta)\in D\},\qquad
 \dd\nu_V=a(u,V)r(u,V)^2\,\dd u\dd\sigma(\vartheta),\qquad
 f=1+|\Gamma|.
\]
There are constants $C_0>0$ and $K>0$, depending on the collar, chart and selected crossing family, such that $\nu_V(D_V)\le K$ and
\begin{equation}\label{eq:fibre-domination}
 m(V)\le C_0\int_{D_V} f\,\dd\nu_V
 \quad\text{for almost every }V\in(V_1,1).
\end{equation}
Consequently, for every finite convex nondecreasing function $\Phi:[0,\infty)\to[0,\infty)$ with $\Phi(0)=0$, and for every $k>0$,
\begin{equation}\label{eq:convex-transfer}
 \int_{V_1}^1\Phi\!\left(\frac{m(V)}{C_0Kk}\right)\dd V
 \le \frac1K\int_D\Phi\!\left(\frac{1+|\Gamma|}{k}\right)\dd\mu_g.
\end{equation}
In particular, if $\Gamma$ belongs to the Orlicz class $L^\Phi(D)$, meaning that $\int_D\Phi(|\Gamma|/b)\dd\mu_g<\infty$ for some $b>0$, then $m\in L^\Phi(V_1,1)$. Equivalently, failure of $m$ to belong to that class on every terminal interval obstructs such a chart.
\end{proposition}
\begin{proof}
The first inequality in \eqref{eq:duality} was proved before any application of H\"older's inequality. Finite total acceleration, which was the only integrability used to select the uniformly bounded angular momenta, follows already from $\Gamma\in L^1$. Thus for every nonnegative compactly supported smooth $\psi$,
\[
 \int_{V_1}^1 m\psi\,\dd V
 \le C_0\int_{V_1}^1\psi(V)\left(\int_{D_V}f\,\dd\nu_V\right)\dd V.
\]
Both functions are locally integrable, and the right-hand density is integrable on the terminal interval by Fubini. The fundamental lemma for nonnegative tests gives \eqref{eq:fibre-domination}. The upper bound for $ar^2$, the bounded length of $I$, and the finite sphere area provide $K$.

For almost every $V$, supplement the measure $\nu_V$ on $D_V$ with an atom of mass $K-\nu_V(D_V)$ at which $f$ is assigned the value zero. Dividing by $K$ makes it a probability measure. By monotonicity and Jensen's inequality,
\[
 \Phi\!\left(\frac{m(V)}{C_0Kk}\right)
 \le\Phi\!\left(\frac1{Kk}\int_{D_V}f\,\dd\nu_V\right)
 \le\frac1K\int_{D_V}\Phi(f/k)\,\dd\nu_V.
\]
Integration proves \eqref{eq:convex-transfer}, also when either side is infinite. For the Orlicz assertion choose $k=2\max\{1,b\}$. Convexity gives
\[
 \Phi((1+|\Gamma|)/k)
 \le\tfrac12\Phi(1/\max\{1,b\})
       +\tfrac12\Phi(|\Gamma|/\max\{1,b\}),
\]
whose integral is finite because $D$ has finite volume. This establishes the class implication. Taking $\Phi(t)=t^p$, $1\le p<\infty$, recovers the power estimates and provides their first-power endpoint directly.
\end{proof}

\begin{remark}\label{orlicz-scope}
The proposition separates two tasks: proving a geometric transfer and determining the actual growth of the original envelope. For example, $\Phi(t)=t\log^\gamma(\mathrm e+t)$, $\gamma\ge0$, is an allowed convex function, but a logarithmic obstruction for a specific development still requires divergence of the corresponding integral of $m$. Failure of every $L^p$ condition with $p>1$ alone does not supply it.

An elementary example makes the distinction precise. Choose consecutive intervals $E_n$ accumulating at $V=1$, of lengths $|E_n|=e^{-n^2-n}$, and put $m=e^{n^2}$ on $E_n$, $n\ge1$. Then $m$ is nondecreasing on their union and tends to infinity at its terminal end, while
\[
 \int m^p\,\dd V=\sum_{n\ge1}e^{(p-1)n^2-n}=\infty\quad(p>1),
 \qquad
 \int m\log^\gamma(\mathrm e+m)\,\dd V<\infty\quad(\gamma\ge0).
\]
The second conclusion follows by comparison with $\sum e^{-n}(1+n^{2\gamma})$. The power divergence persists on every terminal interval. Thus the published power blow-up used below supports Theorem \ref{main}, while \eqref{eq:convex-transfer} is an additional criterion available when sharper radiation information is proved. This example is an integrability model, not an Einstein solution.
\end{remark}

\subsection*{Distribution-level transfer and Lorentz regularity}
A power norm records the total size at one exponent. A decreasing rearrangement retains the size of the largest values on every set of prescribed measure. This allows the same geometric current to distinguish strong and weak integrability at a critical exponent.

For a nonnegative measurable $h$ on a finite measure space $(X,\mu)$, let $h^*$ be its decreasing rearrangement with respect to $\mu$, extended by zero for $t\ge\mu(X)$. Put
\[
 h^{**}(t)=\frac1t\int_0^t h^*(s)\,\dd s\qquad(t>0).
\]
For $1<p<\infty$ and $0<q<\infty$ we use the Lorentz quasinorm
\begin{equation}\label{eq:lorentz-definition}
 \begin{aligned}
 \|h\|_{L^{p,q}(X,\mu)}
 &=\left(\int_0^\infty[t^{1/p}h^*(t)]^q\frac{\dd t}{t}\right)^{1/q},\\
 \|h\|_{L^{p,\infty}(X,\mu)}&=\sup_{t>0}t^{1/p}h^*(t).
 \end{aligned}
\end{equation}
Thus $L^{p,\infty}$ is weak $L^p$. The measure for $m^*$ below is $\dd V$, whereas that for $f^*$ is $\dd\mu_g$ on $D$; these are different measure spaces.

\begin{proposition}\label{rearrangement-transfer}
Under the hypotheses and notation of Proposition \ref{orlicz-transfer}, the fibre domination implies, for every $t>0$,
\begin{equation}\label{eq:submajorization}
 \int_0^t m^*(s)\,\dd s
 \le C_0\int_0^{Kt}f^*(s)\,\dd s,
 \qquad
 m^{**}(t)\le C_0K f^{**}(Kt),\qquad f=1+|\Gamma|.
\end{equation}
For $1<p<\infty$ and $0<q\le\infty$, write $p'=p/(p-1)$ and set
\[
 H_{p,q}=
 \begin{cases}
 (2^{q/p'}-1)^{-1/q},&0<q<1,\\
 p',&1\le q\le\infty.
 \end{cases}
\]
Then
\begin{equation}\label{eq:lorentz-transfer}
 \|m\|_{L^{p,q}(V_1,1)}
 \le C_0K^{1-1/p}H_{p,q}\,
       \|1+|\Gamma|\|_{L^{p,q}(D,\mu_g)}.
\end{equation}
In particular, if the original-side connection belongs to $L^{p,q}(D)$ on the same fixed overlap, then $m$ has the same membership on a late interval. No extra $L^1$ hypothesis is needed, since $p>1$ and the overlap has finite volume.
\end{proposition}
\begin{proof}
Let $E\subset(V_1,1)$ be measurable with $|E|\le t$, and let
\[
 A_E=\{(u,V,\vartheta)\in D:V\in E\}.
\]
Fubini and the slice bound give $\mu_g(A_E)\le Kt$. Integrating \eqref{eq:fibre-domination}, followed by the layer-cake formula, yields
\begin{align*}
 \int_E m\,\dd V
 &\le C_0\int_{A_E}f\,\dd\mu_g\\
 &\le C_0\int_0^\infty
        \min\{Kt,\mu_g(\{f>\lambda\})\}\,\dd\lambda
   =C_0\int_0^{Kt}f^*(s)\,\dd s.
\end{align*}
Since Lebesgue measure is nonatomic, the supremum of $\int_E m$ over $|E|\le t$ equals $\int_0^t m^*$. This follows by taking upper level sets and, where necessary, a portion of a level set; truncation covers unbounded $m$. Hence the first inequality in \eqref{eq:submajorization} holds. Dividing by $t$ proves the second. Zero extension of the rearrangements makes the assertions valid also beyond the total measures.

We prove the needed Hardy bound directly. Set $F(t)=t^{1/p}f^*(t)$. Then
\[
 t^{1/p}f^{**}(t)=\int_0^1 s^{-1/p}F(st)\,\dd s.
\]
For $1\le q\le\infty$, Minkowski's integral inequality, or the supremum inequality when $q=\infty$, and the invariance of $\dd t/t$ under dilations give
\[
 \|t^{1/p}f^{**}(t)\|_{L^q(\dd t/t)}
 \le\left(\int_0^1s^{-1/p}\,\dd s\right)
       \|F\|_{L^q(\dd t/t)}
 =p'\|f\|_{L^{p,q}}.
\]
For $0<q<1$, split $(0,t)$ into dyadic intervals. Monotonicity of $f^*$ gives
\[
 f^{**}(t)\le\sum_{j=1}^\infty2^{-j}f^*(2^{-j}t),\qquad
 t^{1/p}f^{**}(t)\le\sum_{j=1}^\infty2^{-j/p'}F(2^{-j}t).
\]
Using $(\sum a_j)^q\le\sum a_j^q$ for nonnegative numbers, followed by Tonelli and a change of variable,
\[
 \int_0^\infty[t^{1/p}f^{**}(t)]^q\frac{\dd t}{t}
 \le\sum_{j=1}^\infty2^{-jq/p'}\int_0^\infty F(t)^q\frac{\dd t}{t}
 =\frac{\|f\|_{L^{p,q}}^q}{2^{q/p'}-1}.
\]
Finally $m^*\le m^{**}$ and the substitution $s=Kt$ in \eqref{eq:submajorization} give the factor $K^{1-1/p}$ in \eqref{eq:lorentz-transfer}.

For completeness, the integrability needed to construct the selected observer family is automatic. If $q<\infty$, monotonicity gives
\[
 \|h\|_{L^{p,q}}^q\ge
 h^*(t)^q\int_0^t s^{q/p-1}\,\dd s
 =\frac pq\,t^{q/p}h^*(t)^q.
\]
Thus $L^{p,q}\subset L^{p,\infty}$; on a set of measure $N<\infty$,
\[
 \|h\|_{L^1}\le\|h\|_{L^{p,\infty}}
       \int_0^N t^{-1/p}\,\dd t
 =p'N^{1-1/p}\|h\|_{L^{p,\infty}}.
\]
Apply this to $h=|\Gamma|$ before invoking Proposition \ref{orlicz-transfer}. If $N=\mu_g(D)<\infty$, the rearrangement of $1+h$ is $1+h^*(t)$ for $0<t<N$ and zero for $t>N$ (by translation of distribution functions). The function $t^{1/p}\mathbf 1_{(0,N)}(t)$ has finite $L^q(\dd t/t)$ norm for all $0<q\le\infty$. Thus Minkowski for $q\ge1$, $q$-subadditivity for $0<q<1$, and the supremum inequality for $q=\infty$ show directly that adding one preserves membership in all the classes in \eqref{eq:lorentz-definition}. This proves the final assertion.
\end{proof}

\begin{corollary}\label{weak-lp-obstruction}
Under the geometric crossing hypotheses of Lemma \ref{pos}, if a candidate chart has $\Gamma\in L^{p,\infty}$ for some $p>1$, then
\begin{equation}\label{eq:weak-tail}
 \sup_{\lambda>0}\lambda\,
   |\{V\in(V_1,1):m(V)>\lambda\}|^{1/p}
 \le C_0K^{1-1/p}p'\,
      \|1+|\Gamma|\|_{L^{p,\infty}(D,\mu_g)}.
\end{equation}
Consequently, if the left side is infinite on every terminal interval, such a chart cannot exist.
\end{corollary}
\begin{proof}
The left side equals the weak-$L^p$ quasinorm defined in \eqref{eq:lorentz-definition}. Apply Proposition \ref{rearrangement-transfer} with $q=\infty$.
\end{proof}

\begin{corollary}\label{critical-profile}
Fix $p_0>1$ and $\beta\in\R$, and put
\[
 h_\beta(x)=x^{-1/p_0}[\log(\mathrm e/x)]^\beta\qquad(0<x<\varepsilon).
\]
Choose $\varepsilon>0$ sufficiently small that $h_\beta$ decreases with $x$. If the envelope of a collar satisfies $m(V)\ge c\,h_\beta(1-V)$ sufficiently late, then a positive-measure compact-tangential crossing family is incompatible with
\[
 \begin{aligned}
 \Gamma\in L^{p_0,q}&\quad\text{when }0<q<\infty\text{ and }\beta q\ge-1,\\
 \Gamma\in L^{p_0,\infty}&\quad\text{when }\beta>0.
 \end{aligned}
\]
If $m(V)$ is bounded above and below by positive multiples of this profile, its own critical Lorentz membership is exactly
\begin{equation}\label{eq:profile-membership}
 \begin{aligned}
 m\in L^{p_0,q}&\ \Longleftrightarrow\ \beta<-1/q\quad(0<q<\infty),\\
 m\in L^{p_0,\infty}&\ \Longleftrightarrow\ \beta\le0.
 \end{aligned}
\end{equation}
These are criteria for the specified envelope. They assert no such asymptotic for the Einstein developments in Theorem \ref{main}.
\end{corollary}
\begin{proof}
On a terminal interval, decreasing rearrangement of $h_\beta(1-V)$ is $h_\beta(t)$ for $0<t<\varepsilon$. Hence, for finite $q$, its Lorentz integral is
\[
 \int_0^\varepsilon[\log(\mathrm e/t)]^{\beta q}\frac{\dd t}{t}
 =\int_{\log(\mathrm e/\varepsilon)}^\infty y^{\beta q}\,\dd y,
\]
which converges precisely when $\beta q<-1$. The weak quasinorm is the supremum of $[\log(\mathrm e/t)]^\beta$, finite precisely when $\beta\le0$. Pointwise comparison preserves the corresponding rearrangement inequalities. The obstruction follows from Proposition \ref{rearrangement-transfer}.
\end{proof}

\begin{remark}\label{profile-model}
The profile criterion is realized by a smooth interior warped metric, without solving a field equation. On a bounded open interval $I$ and $1-\varepsilon<V<1$, let
\[
 a=1,\qquad r(V)=r_0+\int_V^1h_\beta(1-w)\,\dd w,
 \qquad g=-2\,\dd u\,\dd V+r(V)^2\sigma_{\Sph^2},\qquad r_0>0.
\]
The integral is finite because $p_0>1$. Thus $r$ extends continuously and positively to $V=1$, $r_u=0$, and $-r_V=h_\beta(1-V)$. The local transfer hypotheses hold. Reflect $r$ evenly across $V=1$ and keep $a=1$. This gives a continuous nondegenerate metric extension with a positive-measure family of timelike chart lines crossing the face over a compact subinterval of $I$. Its weak first derivatives, and equivalently its chart connection coefficients, have exactly the critical Lorentz membership in \eqref{eq:profile-membership}, because $\partial_V(r^2)=\mp2r h_\beta$ on the two sides and $r$ is bounded above and below. Reflection doubles the one-variable distribution measure and does not change membership. Product integration over a compact tangential interval and angular patch, with bounded positive volume density, likewise preserves it.

In particular, for $\beta=0$ this reference extension has first derivatives in weak $L^{p_0}$, while Corollary \ref{critical-profile} excludes every finite $L^{p_0,q}$ class for any extension chart with the stated positive-measure crossing family. For $\beta>0$ the obstruction also excludes weak $L^{p_0}$. This shows why weak and strong critical regularity are genuinely different questions. The model is not claimed to solve the Einstein--Maxwell--scalar equations, and its artificial lateral and past boundaries are not covered by this face obstruction.
\end{remark}

\begin{remark}
For the particular solutions of Theorem \ref{main}, failure of $m\in L^r$ for every $r>1$ already implies failure of weak $L^p$ for every $p>1$: on a finite interval $L^{p,\infty}\subset L^r$ whenever $1<r<p$. Thus a weak-$L^p$ reformulation of that global exclusion is not a separate stronger physical theorem. The additional content of \eqref{eq:submajorization}--\eqref{eq:lorentz-transfer} is quantitative control of all distribution scales and fixed-exponent criteria for more general collars. No boundedness theorem for arbitrary rearrangement-invariant spaces is assumed. The Lorentz argument above is restricted to $p>1$; it does not supply a weak-$L^1$ extension obstruction, for which finite total acceleration need not follow.
\end{remark}

\begin{remark}
The sign of the other null expansion is essential to this particular one-current proof. We will verify it for the actual Luk--Oh collars, rather than infer it from a change of extension coordinates. In particular the proof neither asserts that the rotations extend as vector fields nor assumes an extension of the spherical action.
\end{remark}

\begin{lemma}\label{corner}
Suppose a full reference future rectangle has $0<c\le a,r\le C$ and an integrable envelope
\begin{equation}\label{eq:H}
 H(u)=\sup_V(|\partial_u\log a|+|\partial_u\log r|)\in L^1(I).
\end{equation}
A positive-measure family of $L^1$-connection chart verticals cannot eventually stay in the rectangle and tend to its positive-radius corner.
\end{lemma}
\begin{proof}
The rotation momenta are bounded linewise as in Lemma \ref{pos}. Put $K=\partial_u$, $b=-g(K,T)=aT(V)>0$, $h=\log r$, $\ell=\log a$, and $k=K/b$. The warped-product formula $\nabla_YK=\ell_uY(u)K+h_uY_{\rm ang}$ and timelike normalization $2bT(u)=1+q$ give
\[
 T\log b=\ell_uT(u)-h_u q/b-g(k,A),
 \qquad |T\log b|\le 2H(u)T(u)+|A|_T.
\]
Here $|g(k,A)|\le |A|_T$ because $k=T+S$ with $S\perp T$, $g(S,S)=1$. The factor two explicitly bounds $q/b\le2T(u)$. Integration along almost every selected line uses monotonicity of $u$ and finite total acceleration. It gives upper and strictly positive lower linewise bounds on $b$. The identities $T(V)=b/a$ and $T(u)=(1+q)/(2b)$ bound both coordinate speeds linewise. Restrict to uniform upper speed bounds, a common terminal time interval and positive measure. A terminal chart band of time thickness $\varepsilon$ has volume at least $c|E|\varepsilon$, whereas its image in the reference rectangle lies within $O(\varepsilon)$ of each upper null coordinate. Its volume is $O(\varepsilon^2)$ by the bounded reference density and finite sphere volume. This is impossible. In fact just the one displayed tangential envelope is needed for the corner, though both are available in the application. No identification of the candidate graph with the reference corner is used.
\end{proof}

\section{Zero-radius exclusion using only first-order control}\label{sec:zero}
Throughout this section the original region is smooth and strictly trapped, with $r_u,r_v<0$ and $0<r\le R_0<|e|$. The two radius coordinates introduced below measure progress towards collapse rather than towards a prescribed reference null boundary. The three estimates in Proposition \ref{zero} control, respectively, the observer's directional imbalance, its radius clock, and the transverse drift in the null expansions. Put
\begin{equation}\label{eq:vars}
\begin{gathered}
s=\log(R_0/r),\quad M=-rr_u,\quad P=-rr_v,\quad \chi=\frac a{2MP},\\
Z_e=e^2-r^2,\quad \delta=\chi Z_e>0,\quad
N_u=\frac{r^2\phi_u^2}{r_u^2},\quad N_v=\frac{r^2\phi_v^2}{r_v^2}.
\end{gathered}
\end{equation}
The notation $M,P$ does not denote masses. Let $\Du=(r^2/M)\partial_u$, $\Dv=(r^2/P)\partial_v$. In $(s,v)$ coordinates, $\Du=\partial_s$ and $\Dv=\partial_s+(r^2/P)\partial_v^{(s)}$, where the superscript indicates differentiation at fixed radius. The symmetric description uses $(s,u)$. From \eqref{eq:ein} we have
\begin{align}
 M_v=P_u&=-aZ_e/(2r^2), &\Du\log P=\Dv\log M&=-\delta,\label{eq:rflux}\\
 \Du\log\chi&=1+\delta-N_u,&\Dv\log\chi&=1+\delta-N_v.\label{eq:chi}
\end{align}
For example $\chi=(a/|r_u|)/(2rP)$; Raychaudhuri gives $\Du\log(a/|r_u|)=-N_u$, proving the first identity for $\chi$. The other follows by exchange. For regions with interval fixed-null sections, as assumed in Proposition \ref{zero}, each radius level meets each such section at most once. More precisely, the maps $(u,v)\mapsto(s,v)$ and $(u,v)\mapsto(s,u)$ are injective by strict monotonicity on these intervals, and are local diffeomorphisms on the interior, since $s_u=M/r^2>0$ and $s_v=P/r^2>0$. They are therefore diffeomorphisms onto their open images. Write $I_s,K_s$ for the respective $v,u$ projections of these levels; the domains may be disconnected. Differentiating $r$ at fixed $s$ yields $P\dd v=M|\dd u|$ on each level component, and injectivity of the projections gives the same change-of-variables formula for the entire level. Boundary cuts can be omitted from the spacetime integrals. No regularity at $r=0$ is presumed.

\begin{proposition}\label{zero}
Suppose the region has interval fixed-null sections, both coordinate ranges are bounded, and its original-side quantities satisfy
\begin{align}
 \int\!\!\int rP\sqrt\chi(1+\delta+N_u+N_v)\,\dd v\dd s&<\infty,\label{eq:half}\tag{H}\\
 \sup_s\int_{I_s} rP\chi\,\dd v+\int\!\!\int rP\chi(N_u+N_v)\,\dd v\dd s&<\infty,\label{eq:linear}\tag{L}\\
 \int\!\!\int r^3|\partial_v^{(s)}\log P|\,\dd v\dd s+
 \int\!\!\int r^3|\partial_u^{(s)}\log M|\,\dd u\dd s&<\infty.\label{eq:variation}\tag{V}
\end{align}
The double integrals are over the respective radius-coordinate images of the region. Then no positive-measure vertical chart family with original-side $L^1$ connection can eventually stay in the region and tend to $r=0$.
\end{proposition}
\begin{proof}
We supply the details because this is the endpoint needed to exclude arbitrary chart families in the mixed diagram. On a selected vertical let $b=aT(v)$, $b'=aT(u)$ (the prime is part of the name), $B=b/M$, $C=b'/P$, $L=B+C$, $\beta=B/L$, $w=\beta(1-\beta)$, $D=MP/(ar^2)$. Let $j^2=|T_{\rm ang}|_g^2=|J|^2/r^2$, where $J_i=g(X_i,T)$. Killing's equation bounds the $J_i$ on almost every vertical exactly as in the proof of Lemma \ref{pos}; restrict to uniform bounds on subfamilies. Normalization of $T$ gives
\begin{equation}\label{eq:observer}
 T(s)=DL,\quad D=\frac1{2r^2\chi},\quad BC=\chi(1+j^2),\quad
 \frac{\dd v}{\dd s}=\frac{r^2\beta}{P},\qquad \frac{\dd u}{\dd s}=\frac{r^2(1-\beta)}{M}.
\end{equation}
On each line, $s$ is strictly increasing to infinity. A key substitution, valid for any nonnegative reference function $F$ and a selected measurable subfamily $E$ with a common starting $s$ level, is
\begin{equation}\label{eq:coarea}
 \int_E \frac{F(s,v(s,z))}{L(s,z)}\,\dd z
 \le C r^2\int_{I_s} P(s,v) F(s,v)\,\dd v
\end{equation}
for almost every late $s$. For functions of the angle as well one may put the sphere integration on the right; only angle-independent functions are used below. To prove \eqref{eq:coarea}, multiply the volume element by $D/r^2$. In the original radius coordinates this is $P\dd s\dd v\dd\sigma$, since $\partial_s u=r^2/M$. In the candidate chart the same measure along each vertical is $\omega\dd s\dd z/(\lambda r^2 L)$. The embedding is injective, so integration over a selected tube cannot exceed integration over the full reference region. Explicitly, for any nonnegative measurable $F=F(s,v)$ and any nonnegative compactly supported test $\psi(s)$ at levels beyond the common starting level,
\[
 \int_E\int \psi(s)F(s,v(s,z))\frac{\omega(s,z)}{\lambda(s,z)r^2L(s,z)}\,\dd s\,\dd z
 \le 4\pi\int\psi(s)\int_{I_s}PF\,\dd v\,\dd s.
\]
This follows by the one-dimensional substitution along each vertical and the ordinary smooth coordinate change on the original spacetime; it involves no differentiability of $z\mapsto v(s,z)$ on a terminal boundary. Lower bounds for $\omega/\lambda$ give \eqref{eq:coarea} by domination of measures on the $s$ line, and hence the density inequality almost everywhere. The exchanged form follows using $P\dd v=M|\dd u|$. Truncation and monotone convergence allow unbounded nonnegative $F$. Each use below involves finitely many explicitly specified measurable functions on the chosen family, so the exceptional sets of levels can be united before taking a sequence of good levels tending to infinity. In particular, the argument does not take a limit of terminal-label measures.

For clarity, we derive the differential equations needed along the moving observer. The warped-product formula gives
\[
 T\log b=(\partial_u\log a)T(u)-(\partial_u\log r)j^2/b+E_b,
 \quad |E_b|\le |A|_T,
\]
and the exchanged formula for $b'$. Here $K=\partial_u$ and $E_b=-g(K/b,A)$, bounded by $|A|_T$ since $K/b=T+S$ with $S\perp T$ and $g(S,S)=1$. From the null constraint, $(\log a)_u-(\log M)_u=(N_u-1)(\log r)_u$; the mixed equation gives $-(\log M)_vT(v)=\delta DB$. Also $-M T(u)/r^2=-DC$ and $j^2=2bT(u)-1$, so the angular term equals $2DC-1/(r^2B)$. Subtracting $T\log M$ and exchanging the null directions gives
\begin{align*}
 T\log B&=(3-N_u)DC+\delta DB-1/(r^2B)+E_b,\\
 T\log C&=(3-N_v)DB+\delta DC-1/(r^2C)+E_{b'}.
\end{align*}
Consequently, with a dot meaning $\dd/\dd s$ along the observer, and $E_L=\beta E_b+(1-\beta)E_{b'}$,
\begin{align}
 \dot{\log L}&=\delta+w\left(6-N_u-N_v-2\delta-\frac{4}{1+j^2}\right)+\frac{E_L}{T(s)},\label{eq:L}\\
 |\dot\beta|&\le Cw(1+\delta+N_u+N_v)+2w\frac{|A|_T}{T(s)}.\label{eq:beta}
\end{align}
The last bound follows by subtracting the two logarithmic equations and multiplying by $w/(DL)$; the normalization turns the reciprocal terms into $2w(2\beta-1)/(1+j^2)$.

By \eqref{eq:observer}, $\sqrt w\le C\sqrt\chi/(rL)$ with a uniform constant on each bounded-$J$ subfamily. Apply \eqref{eq:coarea} to $F=\sqrt\chi(1+\delta+N_u+N_v)$ and then \eqref{eq:half}:
\[
 \int_E\int_S^\infty \sqrt w(1+\delta+N_u+N_v)\,\dd s\dd z
 \le C\int\!\!\int rP\sqrt\chi(1+\delta+N_u+N_v)\,\dd v\dd s<\infty.
\]
Because $\int |A|_T\dd s/T(s)=\int|A|_T\dd\tau<\infty$, \eqref{eq:L}--\eqref{eq:beta} show that along almost every selected line, with $C_z(s)=\int_S^s\delta\,\dd q$,
\begin{equation}\label{eq:lock}
 Le^{-C_z}\longrightarrow L_*(z)\in(0,\infty),\qquad \beta\longrightarrow0\ \text{or }1.
\end{equation}
Indeed, $w\le\sqrt w$ and the preceding integral bounds the absolute derivative of $\log L-C_z$ and of $\beta$ on almost every line. Thus both quantities converge to finite real limits, and $\int w\dd s<\infty$ forces the limit of $\beta$ to be an endpoint. In particular the limit of $Le^{-C_z}$ is strictly positive.

The next step uses the first-power focusing budget to control the radius clock even if $P$ and $M$ degenerate. Let $A_z=(1-\beta)N_u+\beta N_v\ge0$, $I_z(s)=\int_S^s A_z\dd q$, and $k_z=\chi e^{-C_z}$. Averaging \eqref{eq:chi} with the actual observer fractions gives $\dot{\log k_z}=1-A_z$, hence $k_z=c_z r^{-1}e^{-I_z}$ with $c_z>0$. After countable restrictions, $c_z,c_z^{-1}$ and the comparison of $Le^{-C_z}$ to one are uniformly bounded on common late segments. By \eqref{eq:coarea} with $F=\chi/r$ and $F=\chi(N_u+N_v)/r$,
\[
 \int_E k_z/r\,\dd z\le C\int rP\chi\,\dd v,\quad
 \int_E (k_z/r)A_z\,\dd z\le C\int rP\chi(N_u+N_v)\,\dd v.
\]
Thus $H_z=e^{2s-I_z}$ has uniformly bounded integral on $E$ at almost every late level, and $\int H_z A_z\dd s<\infty$ along almost every line, by \eqref{eq:linear}. Fatou along a sequence of good levels shows $I_z(\infty)=\infty$ almost everywhere, since otherwise $H_z\to\infty$. Integrating $(e^{-I_z})'=-A_ze^{-I_z}$ up to infinity gives
\[
 H_z(s)=\int_s^\infty e^{-2(q-s)}H_z(q)A_z(q)\,\dd q\to0.
\]
In particular
\begin{equation}\label{eq:clock}
 \frac\chi L=\frac{k_z}{Le^{-C_z}}=o_z(r).
\end{equation}
No lower bound for $P$ or $M$ has entered.

At least one of the two locking classes in \eqref{eq:lock} has positive parameter measure. Suppose it is $\beta\to0$. Restrict to a positive-measure subfamily with common late starting $s$ level, $\beta\le 1/2$, $|J|\le C$, $\chi/L\le Cr$. Then $\beta\le2w$ and \eqref{eq:observer} imply
\[
 v'\le\frac{2\chi(r^2+|J|^2)}{PL^2}\le\frac{Cr}{PL}.
\]
The fixed-ray equation \eqref{eq:rflux} and the moving-line chain rule yield
\begin{equation}\label{eq:key}
 \left|\frac\dd{\dd s}(\log P+C_z)\right|=v'|\partial_v^{(s)}\log P|
 \le\frac{Cr}{PL}|\partial_v^{(s)}\log P|.
\end{equation}
Apply \eqref{eq:coarea} to $F=|\partial_v^{(s)}\log P|/P$ and multiply the resulting inequality by $Cr$. Integrating \eqref{eq:key} then gives
\[
 \int_E\int_S^\infty\left|\frac{\dd}{\dd s}(\log P+C_z)\right|\dd s\,\dd z
 \le C\int\!\!\int r^3|\partial_v^{(s)}\log P|\,\dd v\,\dd s<\infty.
\]
Here $S$ is a common sufficiently late level after the restrictions, with the original definition of $C_z$ unchanged. The total variation of $\log P+C_z$ is finite almost everywhere, hence $Pe^{C_z}$ tends to a strictly positive finite limit. By \eqref{eq:lock}, $PL$ does also. But another use of \eqref{eq:coarea}, now with $F=1/P$, gives
\[
 \int_E\frac{1}{PL}\,\dd z\le Cr^2 |I_s|\longrightarrow0
\]
along almost every late level, because the $v$ range is bounded. Fatou contradicts positivity of the pointwise limit of $1/(PL)$ on $E$. If $\beta\to1$, exchange $u,v$ and $M,P$ in \eqref{eq:key} and use the second variation integral and bounded $u$ range. This exhausts the putative positive-measure family.
\end{proof}

\begin{lemma}\label{entries}
Suppose the strictly trapped region in Proposition \ref{zero} has fixed-null interval sections with past entries of either of the following types:
(i) pieces of finitely many smooth compact regular cuts at positive radius, lying in the smooth spacetime and strictly trapped, including their endpoints (so that $M,P,a,r$ have positive minima on the compact cuts); (ii) for the fixed-$v$ rays, a tail of a null cut $u=u_a$ with $M\ge m_a>0$, $0<r\le R_0<|e|$, $P>0$ and $\int a\dd v+\int P\dd v<\infty$; or the exchanged tail $v=v_b$ with $P\ge m_b>0$ for the fixed-$u$ rays. For each direction assume at most one such omitted-end tail; any transitions occur on compact regular cuts. The initial gauges have bounded coordinate ranges. Then after independent increasing null reparametrizations the three integrals \eqref{eq:half}--\eqref{eq:variation} hold. In particular the region excludes collapsing chart families at $\Wone$ regularity.
\end{lemma}
\begin{proof}
Normalize $v$ on a left tail by $\dd\widetilde v=P(u_a,v)\dd v$, so $\widetilde P=1$ on the tail. Its coordinate length is finite by assumption. Smoothly interpolate the derivative of the reparametrization to a positive regular derivative on a compact part before the tail. Do the independent exchanged change for $u$ on a bottom tail. Neither change affects the invariant scalar $\chi$ or $\delta$, the level measures $P\dd v,M\dd u$, or the other normalized flux on its own cut. Both new ranges remain bounded; below we omit tildes.

The two entries along the fixed-$v$ rays have integrable $rP\chi$ and $rP\sqrt\chi$ in $\dd v$, and the symmetric entries integrable in $\dd u$. For compact cuts this follows from smoothness and positive $M,P,a,r$, since the cut pieces project to bounded ranges with at most one past entry per ray. For a left tail the invariant entry integrals are finite already in the old gauge:
\[
 rP\chi=\frac{ra}{2M},\qquad rP\sqrt\chi=r\sqrt{\frac{aP}{2M}},\qquad
 P\delta=\frac{aZ_e}{2M}.
\]
The first and third use $\int a\dd v$, the middle Cauchy--Schwarz and the two assumed integrals. The symmetric tail follows by exchange.

A direct raywise proof of the focusing bounds is shorter than a spacetime boundary-flux argument. By \eqref{eq:rflux}--\eqref{eq:chi}, at fixed $v$,
\begin{align}
 \partial_s(rP\chi)&=-N_u rP\chi,\label{eq:linear-ray}\\
 \partial_s(rP\sqrt\chi)&=-\tfrac12(1+\delta+N_u)rP\sqrt\chi.\label{eq:half-ray}
\end{align}
Integrate on the actual fixed-$v$ interval starting at its regular entry; its future endpoint need not be regular. Integrate the resulting nonnegative inequalities over all $v$. This gives the supremum of the first term in \eqref{eq:linear}, the $N_u$ part of its double integral, and the $1+\delta+N_u$ part of \eqref{eq:half}. The corresponding fixed-$u$ estimates provide the $N_v$ parts because $M|\dd u|=P\dd v$ on each level. Thus \eqref{eq:half} and \eqref{eq:linear} follow, without any extra flux on an outgoing cut. The supremum in (L) is bounded by the integral of the entry value over all fixed-$v$ ray labels, since each individual ray contributes at most its entry value and only those rays present at a given radius level are counted.

Since $Z_e$ is a function of $r$ alone, subtracting \eqref{eq:chi} gives the exact transverse derivative identity
\[
 (r^2/P)\partial_v^{(s)}\delta=\delta(N_u-N_v),\qquad
 r^3|\partial_v^{(s)}\delta|\le e^2 rP\chi(N_u+N_v).
\]
(The exchanged equation may have opposite sign, immaterial for the absolute value.) Its spacetime integral and its counterpart are finite by \eqref{eq:linear}. Along a fixed-$v$ section, $G=r^3\partial_v^{(s)}\log P$ solves
\[
 \partial_s G=-3G-r^3\partial_v^{(s)}\delta.
\]
If its past entry is $s_b(v)$, variation of constants and Tonelli give
\[
 \int\!\!\int |G|\dd s\dd v\le\tfrac13\int |G(s_b(v),v)|\dd v+\tfrac13\int\!\!\int r^3|\partial_v^{(s)}\delta|\dd s\dd v.
\]
On a regular compact cut the entry derivative is bounded (the map to radius coordinates has nonzero Jacobian). On the normalized null tail, $P(s_b(v),v)=1$ and $s_b'(v)=P/r^2$, so differentiating this equality using \eqref{eq:rflux} gives $G(s_b(v),v)=rP\delta$. Its integral is finite by the invariant third entry bound above. Compact transitions cause no loss. The same argument for $M$ proves \eqref{eq:variation}. Proposition \ref{zero} completes the proof.
\end{proof}

\section{Coverage of all collapsing endpoints}\label{sec:coverage}
The coexistence of a singular Cauchy horizon and a spacelike singularity occurs in the examples constructed in \cite{VdMGlobal}; quantitative estimates for the null-to-spacelike transition are developed in \cite{VdMTransition}. The argument below does not require these constructions or their transition asymptotics: it uses the quotient boundary description of Luk--Oh and the first-order estimates of Section \ref{sec:zero}, without imposing strict spacelikeness on the entire zero-radius boundary.

We now establish the reference-region coverage needed for the global proof. Let $\mathcal S$ denote the subset of the future quotient boundary on which $r$ extends continuously to zero, in the sense of \cite[Theorem 4.1(2)(f)]{LO1}; thus it includes any zero-radius endpoints of the Cauchy horizons. All limits in this section are taken in the original quotient closure, not in a candidate extension. Use a bounded increasing double-null embedding of the two-ended quotient furnished by \cite[Theorem 4.1 and Figure 5]{LO1}. Denote the upper interior null coordinates by $A_*,B_*$ (so the two Cauchy horizons lie on $u=A_*$ and $v=B_*$). The future of the initial cut is a relative past order ideal: if $q$ is regular, then every point in the coordinate rectangle with both null coordinates no larger than those of $q$ and strictly above the initial cut is regular. To see this, the connected spacelike initial quotient cut is a decreasing graph. Each past null ray from an interior point meets that cut by the Cauchy property. If a point below $q$ but above the cut were missing, the straight past causal segment from $q$ towards the point would have a first exit from the regular quotient without reaching the initial cut. Its lift with fixed sphere angle is a past-inextendible causal curve missing the Cauchy surface, a contradiction. Here we use that the spherical quotient in the two-ended class has no regular axis, so the lift is defined throughout the regular segment. This gives interval sections and the usual relative rectangle property, including on intersection with the black-hole region between the event horizons. In particular a point in the closure with both coordinates strictly greater than those of a point above the initial cut implies that the latter point is regular.

Write $u_{\mathcal H_1^+},v_{\mathcal H_2^+}$ for the two event-horizon labels in this bounded gauge. By the boundary description, every point of $\mathcal S$ is strictly to the future of both of these coordinate levels: a point on an event-horizon label below the corresponding upper face is regular on the horizon (or lies at or before its initial point), and the remaining upper endpoint on that label is timelike infinity, not a zero-radius endpoint. The nonempty open Cauchy horizons lie strictly beyond the respective event-horizon labels. The upper coordinates really are upper bounds: if a regular point existed strictly beyond the horizontal or vertical boundary line, past order closure would include an earlier point of the corresponding null-infinity segment (above the initial cut) in the regular quotient. This contradicts the boundary description. Each upper range is approached in the black hole because the corresponding positive-radius Cauchy horizon is nonempty. By the same boundary description, a zero-radius point on one of these faces lies at or after the endpoint of its positive-radius horizon, and if the two faces meet at positive radius, the corner has a full rectangle below it. In this argument all coordinate changes on open regular regions are smooth and increasing in their respective single null variables. We will not require their differentiability on the boundary.

For a point of the zero-radius set $\mathcal S$ on a horizontal upper face, the earlier positive-radius Cauchy horizon is nonempty and its radius tends to zero at its final endpoint. To justify the last assertion, let $u_h$ be the final label of the horizontal Cauchy horizon. If the zero-radius point is that endpoint, the assertion follows from the continuous radius limit in \cite[Theorem 4.1(2)(e)--(f)]{LO1}. If it has larger label $u_q$, then every point with $u_h<u<u_q$ on the same upper face belongs to the quotient closure: use a sequence of regular points converging to $(u_q,B_*)$ and the relative past order property on their horizontal sections. These intervening points are neither at infinity nor on an open positive-radius Cauchy face, and hence belong to $\mathcal S$ by the boundary description. Choose such points converging to $(u_h,B_*)$, and regular points arbitrarily close to them with radii tending to zero. Continuity of the radius at the final Cauchy-horizon endpoint forces its radius to be zero. This uses continuity in the original quotient closure, not in the candidate extension. The same holds on a vertical face. Under the radiation bound on the corresponding end, the following local inputs follow from \cite[Theorem 5.5, Lemmas 10.3--10.5]{LO1}: on compact portions of the positive-radius horizon, the compactified null metric is continuous and positive, the mixed derivative $(rr_u)_V=(rr_V)_u$ is uniformly bounded, and $r_V\to-\infty$ on the horizontal face in its regular compactification. These facts will also be reviewed in Section \ref{sec:source}.

\begin{lemma}\label{anchor}
Assume the horizon inputs just stated, in particular the radiation lower bound on the corresponding end. On the horizontal Cauchy horizon ending at zero radius, for each $0<R_0<|e|$ there are interior labels $u_a$ arbitrarily close to its endpoint with $r_H(u_a)<R_0$ and a late tail of $u=u_a$ satisfying
\[
 M\ge m_a>0,\quad P>0,\quad r<R_0,\quad \int a\dd v+\int P\dd v<\infty.
\]
There is an exchanged statement on the vertical face.
\end{lemma}
\begin{proof}
On any compact positive-radius horizon subinterval, use the regular transverse compactification $V$ and a smooth increasing tangential parameter $u$. Since $M_V$ is bounded, $|M(u,V_2)-M(u,V_1)|\le C|V_2-V_1|$ uniformly in $u$ on that interval. Thus $M$ converges uniformly there to a continuous $M_H$. For two labels $u_1<u_2$, pass to the limit in
\[
 r(u_2,V)^2-r(u_1,V)^2=-2\int_{u_1}^{u_2}M(u,V)\,\dd u.
\]
It follows that $r_H^2$ is continuously differentiable and $(r_H^2)'=-2M_H$. As $r_H$ is positive on the interval and tends to zero at its endpoint, the mean value theorem supplies a label with $M_H>0$ arbitrarily near that endpoint, where $r_H<R_0$. The horizon instability gives $P>0$ sufficiently late. On the late tail $M_v=-aZ_e/(2r^2)<0$ in any regular interior $v$ gauge, so $M$ is bounded below and $\int a\dd v<\infty$ because $Z_e/(2r^2)$ has a positive lower bound. Finally $P\dd v=-\tfrac12\dd(r^2)$ along the tail; hence its integral is finite. These two integrals are invariant under a reparametrization of $v$. A tangential reparametrization multiplies $M$ by a fixed positive factor on the chosen ray. This proves the assertion in the bounded global gauges.
\end{proof}

\begin{proposition}\label{coverage}
Under the two-ended boundary description and positive-radius horizon inputs above, each $q\in\mathcal S$ has a relative neighborhood with the following property: every interior future timelike curve tending to $q$ eventually lies in a strictly trapped small-radius reference domain satisfying the entry hypotheses of Lemma \ref{entries}. Consequently, a positive-measure family of future chart verticals cannot have its quotient endpoints in $\mathcal S$ if the original-side connection is in $L^1$.
\end{proposition}
\begin{proof}
All constructions take place in the bounded global double-null coordinates; compact regular pieces can include pieces of the initial cut. The needed small-radius domains have interval fixed-null sections: once a radius value has decreased below a threshold along a future null ray with negative derivative, the null constraint prevents a return. We give the selection separately for the three endpoint types, including the one-sided null endpoint for which an assertion about the ray at the exact endpoint label is not justified by order closure alone.

\smallskip\noindent\textit{Interior coordinates: $u_q<A_*$ and $v_q<B_*$.}
Choose $u_+>u_q$ and $v_+>v_q$ below the upper bounds. By the nonempty open Cauchy faces there are regular black-hole points $p^u,p^v$ with $u(p^u)>u_+$ and $v(p^v)>v_+$. Choose $u_a$ strictly between $u_{\mathcal H_1^+}$ and $\min\{u_q,u(p^v)\}$, and $v_b$ strictly between $v_{\mathcal H_2^+}$ and $\min\{v_q,v(p^u)\}$. Both intervals are nonempty. Each above-initial-cut point of the intended left segment lies in the relative past of $p^v$, and each such point of the bottom segment lies in the relative past of $p^u$. Thus these segments, including their finite upper ends, are contained in the smooth quotient or meet the regular initial cut. This selection does not presume that the two upper coordinates $(u_+,v_+)$ belong to the quotient. By past order closure, the left cut $u=u_a$ through $v=v_+$ and bottom cut $v=v_b$ through $u=u_+$, restricted to the future of the initial cut, are regular wherever present. If they do not meet above the initial cut, join them by the intervening compact regular piece of that cut. These are compact regular past entries of the resulting rectangle. Their radii have a positive minimum $m$. Choose $R_0<\min(m,|e|)$. On the sublevel $r\le R_0$, the radius must have decreased from at least $m$ along each past null ray, so the mean value theorem and the corresponding Raychaudhuri inequality imply $r_u,r_v<0$. Each fixed-null ray entering the sublevel has a regular entry at $r=R_0$; it cannot recross to larger radius. The set of these entry points is compact in the smooth quotient: it cannot accumulate on the zero-radius set, and the rectangle does not meet a positive-radius horizon. Its portions on artificial cuts are still in the smooth original geometry. Since $r_u,r_v<0$ there, the level is smooth and is a graph over each null coordinate on its respective projection. Compactness and bounded widths give all the regular entry inputs of Lemma \ref{entries}. The original radius tends continuously to zero at $q$, so this sublevel contains every sufficiently late portion of a curve tending to $q$.

\smallskip\noindent\textit{A single upper face: $v_q=B_*$, $u_q<A_*$.}
Let $u_h\le u_q$ denote the final label of the positive-radius horizontal horizon. Choose a lower label $u_-<u_h$ on that horizon and $u_+\in(u_q,A_*)$. Choose a regular black-hole point with $u>u_+$ and take a bottom coordinate $v_b$ strictly between $v_{\mathcal H_2^+}$ and its $v$ coordinate. This is possible since the other positive-radius Cauchy horizon is nonempty. By order closure, the bottom cut on $[u_-,u_+]$ above the initial surface is regular. Include the corresponding compact piece of the initial cut where needed. Their radii have a common positive lower bound $m$; if the bottom is partly below the initial surface, only the actual regular past-entry pieces are included. Choose $0<R_0<\min(m,|e|)$ and then an anchor $u_a\in(u_-,u_h)$ from Lemma \ref{anchor} with $r_H(u_a)<R_0$ and $M_H(u_a)>0$.

Consider the part of $[u_a,u_+]\times[v_b,B_*)$ above the initial cut in the original quotient. Its left ray exists up to $B_*$, since $u_a$ is a positive-radius horizon label. Its entry on the bottom or initial cut has radius at least $m$, whereas its terminal radius is less than $R_0$. Along that ray $r$ crosses $R_0$ once, with $r_v<0$, and remains below it by Raychaudhuri. On the entire portion after this crossing, $M_v<0$ and its limiting $M_H$ is positive. Thus $M\ge M_H>0$ there, not just at the very late end. It follows that the left small-radius tail is strictly trapped and has the two finite integrals in Lemma \ref{anchor} (the finite initial piece of the tail is regular).

Now take the whole sublevel $r\le R_0$ in this rectangle. Along each fixed-$u$ ray its past entry on the bottom or initial cut has radius at least $m$, so $r_v<0$ at all sublevel points. Along each fixed-$v$ ray, either the regular past entry has radius at least $R_0$, in which case the same mean-value/Raychaudhuri argument gives $r_u<0$ in the strict sublevel, or it lies on the already trapped anchored tail, in which case $r_u<0$ propagates. At $r=R_0$ the strict inequality follows by the same argument if the past radius is larger, or from propagation from the anchor crossing. Hence the level is regular and strictly trapped wherever it is used as a past entry. The sublevel sections are intervals. More precisely, every fixed-$u$ ray enters through the regular level $r=R_0$, because its bottom or initial entry has radius at least $m>R_0$. Every fixed-$v$ ray enters either through that level or through the unique left anchored tail. Thus there is no omitted singular entry in the second null direction; both families of focusing and variation budgets required by Lemma \ref{entries} have specified past data.

The $r=R_0$ portion is compact: for all sufficiently late $v$, the left anchor has $r(u_a,v)<R_0$ and $r_u<0$. The fixed-$v$ Raychaudhuri inequality propagates $r_u<0$ across the actual regular section, so all points to its right in the rectangle have $r<R_0$. No entry at $r=R_0$ can approach $v=B_*$. The other upper cut $u_+$ lies strictly below $A_*$; away from $v=B_*$ the only possible singular boundary is the zero-radius set, which cannot contain a limit of an $R_0$ level. The past regular pieces have radius at least $m>R_0$. A finite cover of this compact regular level by smooth compact regular arcs provides the cuts in Lemma \ref{entries}. This proves finiteness of the regular entry inputs, including near the transition to the anchor. Lemma \ref{entries} applies. This region contains all sufficiently late interior points near $q$ with $r<R_0$, and therefore every curve with that quotient endpoint eventually lies in it.

The crucial point is that we did not assume that the ray $u=u_q$ reaches $v=B_*$ in the smooth quotient, nor that a late horizontal cut extends smoothly beyond $u_q$. Both may fail for a general past-closed quotient with a null piece of the zero-radius boundary. The compact regular past cut was chosen first and the horizon anchor afterward. The case $u_q=A_*,v_q<B_*$ is the exchange of this construction.

\smallskip\noindent\textit{Both upper faces: $q=(A_*,B_*)$.}
Since this is a closure point, past order closure gives the full regular rectangle below it (intersected with the future of the initial cut). Choose $R_0<|e|$ and one anchor on each of the two faces: a left label $u_a$ and a bottom label $v_b$. Their two rays need not meet at small radius. Choose $u_1>u_a$ so far along the bottom anchor $v=v_b$ that $r<R_0$ and $r_u,r_v<0$ there for $u\ge u_1$. Choose $v_1>v_b$ sufficiently late so that the same holds along $u=u_a$ for $v\ge v_1$. In addition choose $v_1$ so that $r_v(u,v_1)<0$ for all $u\in[u_a,u_1]$: each such ray reaches the upper face, and its derivative is eventually negative either by the positive-radius instability or, when its terminal radius is zero, by the mean value theorem and Raychaudhuri. Negativity at a regular point persists on a neighborhood of its $u$ label and at all later $v$ on those rays. Compactness of the indicated label interval yields a common $v_1$. For $u\ge u_1$, negativity of $r_v$ propagates from the bottom anchor. Negativity of $r_u$ propagates from the left anchor at every $v\ge v_1$, so the entire strip $u\ge u_a,v\ge v_1$ is trapped and has $r<R_0$. All chosen compact connectors can be put above the initial cut by increasing the late cuts.

By the exchanged compactness argument choose $u_2\ge u_1$ with $r_u(u_2,v)<0$ on $v\in[v_b,v_1]$. The strip $u\ge u_2,v\ge v_b$ is then also trapped and small-radius: for $v\le v_1$, propagate $r_u<0$ from $u_2$ and $r_v<0$ from $v_b$, and use the first strip for $v\ge v_1$. Their union
\[
 \{u\ge u_a,v\ge v_1\}\ \cup\ \{u\ge u_2,v\ge v_b\}
\]
inside the original quotient is a staircase domain with interval sections. For fixed-$v$ rays the past entry is on the left anchored tail when $v>v_1$, and otherwise on the compact connector $u=u_2$, $v\in[v_b,v_1]$. For fixed-$u$ rays it is on the bottom anchored tail when $u>u_2$, and otherwise on the compact connector $v=v_1$, $u\in[u_a,u_2]$. The boundary rays at the two joining labels may be assigned to either adjacent piece. These are precisely the entries of Lemma \ref{entries}, all connectors being compact and strictly trapped. The domain contains every sufficiently late portion of a curve tending to the corner.

In each case the constructed region contains a relative neighborhood of $q$ in the original quotient near $r=0$; continuity of the zero limit allows shrinking the neighborhood so that all original points in it lie in the region. The relative closure is second countable. Thus a countable collection of such neighborhoods covers $\mathcal S$. For chart lines with endpoints in $\mathcal S$, continuity to their quotient endpoints and countable restrictions to common starting times yield a positive-measure family in one of the regions if the original family has positive measure. Lemma \ref{entries} and Proposition \ref{zero} contradict this. We have made no assumption of strict spacelikeness, of the absence of flat fibers, or of any density for the boundary chart's terminal-label measure.
\end{proof}

\section{Matching the published analytic inputs}\label{sec:source}
\begin{proposition}\label{collars}
Under the hypotheses of Theorem \ref{main}, on every compact interior portion of either positive-radius Cauchy horizon there is a regular compactification satisfying Lemma \ref{pos} for every $p>1$. The metric on such a collar is continuous and $W^{1,1}$ up to the face. If the two faces meet at positive radius, a full doubly compactified corner rectangle satisfies Lemma \ref{corner}.
\end{proposition}
\begin{proof}
For the horizontal face use $(u,V)$ of \cite[Theorem 5.5]{LO1}, with $V\uparrow1$. The bounds in their proof, specifically (10.1), (10.4)--(10.7) and Lemma 10.4, provide $0<c\le r,a\le C$ and integrable mixed envelopes for the derivatives of $r,\phi,\log a$ on compact interior horizon strips. The finite upper radius can be chosen $<|e|$ in a late collar (see the proof of their Theorem 5.5 in Section 10); the positive lower radius is ensured away from zero endpoints. Since $r$ is bounded above and below, the envelope \eqref{eq:H} follows. Crucially, the proof of Theorem 5.5 in Section 10 of \cite{LO1}, explicitly propagates $r_u/\Omega^2<0$ from the initial data by the null constraint. Thus $r_u<0$ on the late characteristic rectangle used here, with no extra trapping assumption. Restriction to a smaller compact tangential interval preserves this sign. The derivative envelopes in the two directions also give $r,a\in W^{1,1}$ in the open collar, with continuous positive limits. Their (5.19) and Proposition C.1 imply $-r_V(u_*,V)\to\infty$ and $r_V(u_*,\cdot)\notin L^p$ for all $p>1$ on every terminal interval, for a fixed interior $u_*$. Indeed Proposition C.1 tests the contraction of $\Gamma^u_{AB}=2\Omega^{-2}r r_V\sigma_{AB}$ with the inverse round metric, with weight $\Omega^2\dd V$; all factors except $r_V$ are uniformly comparable to constants. On the bounded strip, \eqref{eq:ein} gives
\[
 |r(u,V)r_V(u,V)-r(u_*,V)r_V(u_*,V)|\le C|u-u_*|\le C_1.
\]
Consequently $-r_V\ge m(V)$ for all sufficiently late $V$, where one may take
\[
m(V)=C^{-1}(-r(u_*,V)r_V(u_*,V)-C_1)_+.
\]
Here $C$ is an upper bound for $r$ on the collar. Since $r(u_*,V)$ has a positive lower bound, subtraction of a bounded constant and division by $C$ preserve the failure of every $L^p$ condition with $p>1$ on each terminal interval. The divergence to $+\infty$ ensures the sign is uniform. The uniform lower bound $-r_V\ge m$ and $r_u<0$ verified above give exactly the two sign hypotheses in Lemma \ref{pos}. This verifies that lemma in the original compactification, not in an assumed extension coordinate system. It also gives exactly the local horizon inputs of Lemma \ref{anchor}. Interchange directions for the other face.

For a positive-radius corner, the double compactification $(U_{CH_2^+},V_{CH_1^+})$ is that of \cite[Remarks 5.6 and 10.6]{LO1}. Each of its two past sides, near its own future endpoint, lies in the preceding one-face collar in the corresponding transverse gauge. Along such a fixed opposite coordinate the one-variable reparametrization of that opposite coordinate only changes $\log a$ by a constant. Thus the two integrals of the side derivatives appearing in their (10.4) are finite. The positive corner radius and $r<|e|$ on a sufficiently late rectangle supply uniform (10.1) in both gauges; positive-radius continuity at the corner is part of their boundary description, and the upper bound follows by choosing a fixed interior horizontal-face label with late radius $<|e|$ (as in the proof of Theorem 5.5 of \cite{LO1}) and propagating the negative $r_u/a$ sign along each fixed $V$ ray into the full late rectangle. This bounds every subsequent radius by that on the chosen left ray. Apply Lemma 10.3 on finite rectangles with those uniform constants, then pass to their exhaustion. The two mixed $L^1$ envelopes are obtained on the entire late rectangle. Integrating the bounds on the derivatives of $\log a$ from a regular point proves boundedness of $|\log a|$ there, so $a$ has both positive lower and finite upper bounds. This is the nondegeneracy needed for Lemma \ref{corner}; it does not follow merely by saying that the components have a continuous limit. For completeness, the same estimates give continuous limits by integrating in the two directions, as in Lemma 10.4. The full product below the corner follows from order closure. This establishes the required corner hypotheses.
\end{proof}

\begin{corollary}\label{one-horizon}
Assume the admissible two-ended setting of Theorem \ref{main}, but impose the radiation lower bound only on the first event horizon. No candidate future chart with original-side $L^p$ connection, $p>1$, can have a positive-measure family of verticals converging to compact interior portions of its corresponding positive-radius Cauchy horizon. The other event horizon need not satisfy a lower bound for this local assertion.
\end{corollary}
\begin{proof}
The matching of the collar on that face in Proposition \ref{collars} uses only the radiation bound on its own end. A countable collection of compact tangential intervals reduces a positive-measure crossing family to one collar. Its envelope fails $L^p$ on every terminal interval by \cite[Proposition C.1]{LO1}. Lemma \ref{pos} gives the contradiction. The proof of the global theorem uses both bounds because a future chart can instead reach the other face.
\end{proof}

\begin{proposition}\label{exterior}
For the admissible smooth two-ended developments in Theorem \ref{main}, every future-inextendible timelike geodesic of finite proper time must enter the open black-hole interior. This assertion does not require the radiation lower bounds.
\end{proposition}
\begin{proof}
We adapt the exterior method of \cite[Appendix A, Theorem A.2 and Proposition A.14]{Sbierski}. In particular, the $(V,r)$ representation and the geodesic calculation below are the ones underlying that method. Here we use a differential inequality for $h\dot V$ directly, so that no uniform upper bound for $h$ or $f$ is required to rule out the infinite-$V$ exits. We verify the remaining late-exterior signs and lower bound from the nonperturbative Luk--Oh estimates.

For $\omega_0>3$ the same datum is in particular $3$-admissible, so in invoking the exterior estimates we may use $\min\{\omega_0,3\}$. In the initial-data-normalized gauge the initial quotient curve is an affine decreasing graph, by (5.1) of \cite{LO2}. Both of its null parameters have full real range. Use the initial-data-normalized advanced coordinate $V$ of \cite[Section 5.1]{LO2} and a regular retarded coordinate $U$ across the event horizon of one exterior. Their Definition 3.6 and Proposition 3.7 give the exterior's order description and $r_U<0$, $r_V\ge0$, as well as the limits $\varpi_H>|e|$ and $r_H=\varpi_H+\sqrt{\varpi_H^2-e^2}$ for its renormalized mass and radius. Let $F_0=1-2\varpi/r+e^2/r^2$ and $\kappa=-a/(2r_U)>0$. The equations give $r_V=\kappa F_0$ and $\kappa_U\le0$. The lower bound (5.16) in \cite[Theorem 5.5]{LO2} for $r_V/(1-\mu)$ is a lower bound for $\kappa$ in their late characteristic rectangle. It is unchanged by the retarded-coordinate normalization $u=u(U)$, since $a$ and $r_U$ acquire the same factor. For each sufficiently late finite $V$ it extends to the event horizon in the regular $U$ gauge by continuity of $-a/(2r_U)$, using $r_U<0$ there. If the quotient expression is singular at a zero of $F_0$, this latter expression is the one used. At each sufficiently late $V$ the segment from any exterior point at that $V$ to the event horizon is regular: the horizon point exists by the exterior diagram, and the intervening segment is above the decreasing initial graph and in the relative past of the horizon point. Thus monotonicity implies $\kappa\ge c>0$ throughout the late exterior, even outside that rectangle. The mass equation \cite[(2.8)]{LO2}, $\varpi_U=\tfrac12(1-\mu)r^2\phi_U^2/r_U$ gives $\varpi_U\le0$ there (equivalently, substitute $1-\mu=-2r_Ur_V/a$). Writing $r_H(V)$ and $\varpi_H(V)$ for the values on the event horizon at finite $V$, we have $r(U,V)\ge r_H(V)$ and $\varpi(U,V)\ge\varpi_H(V)$. The limiting horizon values obey $\varpi_H>|e|$ and $r_H=\varpi_H+\sqrt{\varpi_H^2-e^2}$, so $\varpi_H-e^2/r_H=\sqrt{\varpi_H^2-e^2}>0$. It follows that on the entire sufficiently late exterior $r\ge r_*>0$ and $\varpi-e^2/r>0$.

Use $(V,r)$ on this region, since $r_U<0$, writing $g=-f\dd V^2+h\dd V\dd r+r^2\sigma$ with $h=4\kappa$, $f=4\kappa r_V$, and $g_{Vr}=h/2$. The mixed radius equation or the equivalent mass formula gives
\[
 h_r=4\kappa_U/r_U\ge0,\qquad
 fh_r-f_rh=-16\kappa^2 r_{UV}/r_U\le0,
 \quad r_{UV}/r_U=2\kappa(\varpi-e^2/r)/r^2.
\]
If a future unit timelike geodesic has rotation momentum magnitude $J$, then $J$ is constant. With dot meaning proper-time derivative, its normalization and $V$ equation are
\[
 h\dot V\dot r=-1-J^2/r^2+f\dot V^2,
 \qquad \ddot V=-(h_V+f_r)\dot V^2/h+2J^2/(hr^3).
\]
The latter follows directly from the $r$ Euler--Lagrange equation of the geodesic Lagrangian. Differentiating $h\dot V$ and substituting yields
\[
 \frac{\dd}{\dd\tau}(h\dot V)=
 -\frac{h_r}{h}(1+J^2/r^2)
 +\frac{fh_r-f_rh}{h}\dot V^2+2J^2/r^3
 \le 2J^2/r_*^3.
\]
As $h\ge4c$ and $\dot V>0$, integration from a regular point $\tau_0$ gives $h\dot V(\tau)\le h\dot V(\tau_0)+2J^2(\tau-\tau_0)/r_*^3$. The remaining finite proper time would force $\dot V$ and therefore $V$ to stay bounded. The two exterior infinite future exits are at $V\to\infty$ in this gauge (\cite[Theorem 4.1 and Figure 5]{LO1}; \cite[Sections 5.1, 5.3]{LO2}). Alternatively, an exterior future curve with bounded $V$ has bounded $U$ as well, by monotonicity and $U\le U_{\mathcal H^+}$. Its finite limiting pair is above the initial cut and belongs to the regular exterior including its event horizon, by \cite[Definition 3.6 and Proposition 3.7]{LO2}. Thus no exterior infinite future exit can be reached in finite proper time. This argument needs no global upper bound on $\kappa$ and no small perturbation hypothesis.

In the bounded quotient the monotone null coordinates have limits. Past initial or spatial-infinity endpoints are impossible for a future timelike curve starting above the initial surface. A finite regular exterior or event-horizon endpoint is not an obstruction to continuation: on a compact smooth quotient neighborhood the causal inequality bounds the angular travel by $C\sqrt{\Delta U\Delta V}$, using Cauchy--Schwarz, so the curve has an original limit with a sphere label. In a smooth temporal chart there, its spatial velocities relative to the temporal coordinate $t_0$ are bounded by the cones. With $x^0=t_0$ and indices $\mu,\nu$ ranging over all four coordinates, the time component of the geodesic equation yields
\[
 \frac{\dd\log\dot t_0}{\dd t_0}=-\Gamma^{0}_{\mu\nu}\frac{\dd x^\mu}{\dd t_0}\frac{\dd x^\nu}{\dd t_0}.
\]
The right-hand side is bounded on a smaller compact neighborhood of the regular limit. Hence $\dot t_0$ is bounded above and away from zero, and the cone bounds give bounded proper-time spatial velocities. The geodesic equation then bounds their proper-time derivatives; the velocity has a limit and the smooth geodesic ODE continues it. At a regular event-horizon point any future timelike continuation enters the black-hole region. Exchanging directions treats the other exterior. This proves the claimed entry alternative for the geodesics, not a completeness theorem for arbitrary accelerated curves.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}
\begin{proof}[Proof of Theorem \ref{main}]
Suppose a future continuous extension has original-side $L^p$ connection on a relatively compact future graph chart for some $p>1$. This includes any future $\W$ extension: choose a future graph chart by \cite[Proposition 2.6]{Sbierski}, restrict to a compact chart neighborhood, and use \eqref{eq:reg}. Proposition 2.11 of that work supplies a future-inextendible timelike geodesic lying below its graph and reaching the graph in that chart. Its proper-time length is finite because the coordinate time interval, cone slopes and metric coefficients are bounded. Proposition \ref{exterior} implies that it contains a point in the open black-hole interior; if necessary shrink around a regular point on the geodesic in the chart, retaining the portion below the future graph. The black-hole interior is a future set by the exterior/horizon definition in the two-ended diagram. A small open spatial ball at the candidate chart time of this point therefore gives a positive-measure family of vertical timelike curves that remain in the original black-hole interior until they reach the graph.

The monotone bounded quotient coordinates have limits along every such vertical. An original interior limit is impossible: in a compact regular quotient neighborhood, the causal angular inequality gives an angular limit and hence an original spacetime limit, which would also be the limit in the extension by continuity of the embedding. This contradicts that the graph lies outside the image. Event horizons, the initial surface and the exterior infinities cannot be approached from this family, since both its null coordinates are strictly beyond the event-horizon lower coordinates at the starting slice and thereafter increase. The published quotient boundary therefore leaves only the zero-radius set, the open positive-radius Cauchy faces, and a possible positive-radius intersection of the two faces. These are measurable endpoint types (limits of coordinate functions; the radius has the prescribed continuous limits on these boundary sets).

Since the below-graph chart has finite metric volume, its $L^p$ bound implies $L^1$ control. At zero radius Proposition \ref{coverage} rules out a positive-measure subfamily using only this first-order control. At an open positive-radius face, a countable family of compact interior tangential collars, together with restriction to common starting times, gives the hypotheses of Lemma \ref{pos} on a positive-measure subfamily if that endpoint type has positive measure. Proposition \ref{collars} supplies the uniform non-$L^p$ lower envelope in that collar. The localized proof of Lemma \ref{pos} works even when other chart lines approach other endpoint types. Finally the positive-radius corner, if present, is excluded for a positive-measure subfamily by Lemma \ref{corner} and Proposition \ref{collars}. Thus every endpoint type has zero parameter measure, contrary to the open starting ball. This proves inextendibility for every finite $p>1$; the case $p=\infty$ follows by local inclusion.

For the existence direction use a compact interior portion of a nonempty positive-radius Cauchy horizon. In the reference compactification, Proposition \ref{collars} gives $a,r$ continuous and bounded away from zero, with integrable first derivatives. Reflect these coefficients evenly across $V=1$ on a small product collar with tangential interval compactly inside the face. Reflection preserves continuity and $W^{1,1}$ by the elementary Sobolev reflection property on a product domain, and preserves positive metric coefficients. Attach the reflected collar to the original spacetime along the common smooth open part. More precisely, use the disjoint union of the original manifold and the open product $I'\times(V_0,1+\varepsilon)\times\Sph^2$, with $I'$ an open interval compactly contained in the tangential coordinate range of the collar. Identify precisely the part $V<1$ of the added product with its reference-coordinate image in the original manifold. Both gluing maps are open smooth embeddings. The quotient is Hausdorff: a possible inseparable pair would be a point of the original manifold and a point of the added product with $V\ge1$, approached by a sequence in the common part converging to both. In the original bounded global double-null coordinates the latter sequence tends to the upper horizon coordinate, which no point of the smooth original manifold has. This is impossible. The open embeddings also give second countability and the compatible smooth atlas. The block metric on the added product is Lorentzian, agrees on the overlap, and is time oriented by the same future null-coordinate convention. The resulting metric is a continuous nondegenerate $W^{1,1}_{\loc}$ metric in the smooth extended chart, and a curve with $u=u_0+\varepsilon t$, $V=1+t$, fixed sphere angle and $\varepsilon>0$ crosses the added face in a future timelike direction. No field equation beyond the face is asserted. Thus $1\in\mathcal S^+(g)$ and all $p>1$ are excluded, proving the formula.
\end{proof}
\begin{proof}[Proof of Corollary \ref{gen}]
The nonzero radiation quantities on the two ends imply the two required integrated lower bounds by \cite[Theorem 6.1]{LO1}, equivalently \cite[Theorem 4.1]{LO2} on each end. To check the compatibility of exponents explicitly, put $\sigma=\min\{\omega_0,3\}>2$. The lower bound holds for every $\alpha>2\sigma+1$, in the horizon-normalized gauge, and the Price-law upper estimate allows $s<\sigma$ arbitrarily close to $\sigma$ (see \cite[Theorem 4.4, Remarks 5.2--5.3 and Appendix B]{LO1}). Choose $s>2$ so close to $\sigma$ that $4s-2>2\sigma+2$. Choose a noninteger $\alpha>2\sigma+1$ close enough to $2\sigma+1$ that $\lceil\alpha\rceil\le 2\sigma+2$. Then $\lceil\alpha\rceil\in[3,4s-2)$ as required. The horizon-gauge change described in the cited Appendix B has a derivative bounded above and below and preserves the corresponding polynomial weighted divergence. Their genericity assertions supply the topologies and the nonvanishing classes; we make no new genericity assertion outside those classes. Apply Theorem \ref{main}.
\end{proof}

\subsection*{Scope of the result}
The geometric estimates in Section \ref{sec:pos} use no Einstein equation. The collapsing-radius proof in Sections \ref{sec:zero}--\ref{sec:coverage} uses the fixed-charge equations, the coarea identity, and the half- and first-power focusing budgets. In particular, the anchored-entry construction chooses the compact regular past cut before selecting the horizon anchor, so it does not presume a regular ray at the exact terminal label or strict spacelikeness of the zero-radius boundary. The exterior argument adapts \cite[Appendix A]{Sbierski} to the late nonperturbative region by using the lower red-shift bound and monotonicities. The published analytic inputs are \cite[Theorems 4.1 and 5.5, Lemmas 10.3--10.5, Remarks 5.6 and 10.6, Proposition C.1]{LO1} and \cite[Proposition 3.7 and Theorem 5.5]{LO2}; the genericity corollary uses the horizon lower-bound theorem. The future chart and timelike geodesic endpoint theorems are \cite[Propositions 2.6 and 2.11]{Sbierski}. No theorem assuming a symmetric extension is invoked.

The existence and exclusion results together identify the exact power threshold. They do not imply continuous inextendibility, nor a sharp logarithmic endpoint for the actual Einstein solutions. The extension is one of the metric only; no Einstein equation on the added side is asserted. The paper treats the stated smooth two-ended spherical model, not general nonspherical or Kerr data.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author takes responsibility for the content of the manuscript.

\end{document}